\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,booktabs,tikz,fancyhdr}
\usepackage[margin=.88in,top=.93in,bottom=.89in,headheight=15pt]{geometry}
\usepackage[bookmarksnumbered=true]{hyperref}
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenrightbt}{23A0}
\pdfglyphtounicode{parenleftex}{239C}
\pdfglyphtounicode{parenrightex}{239F}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{producttext}{220F}
\pdfglyphtounicode{uniontext}{22C3}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{tildewide}{007E}
\definecolor{ink}{HTML}{192F42}
\definecolor{sea}{HTML}{00675F}
\definecolor{rust}{HTML}{A14018}
\definecolor{slate}{HTML}{475F70}
\hypersetup{colorlinks=true,urlcolor=sea,linkcolor=sea,citecolor=sea,pdfauthor={Adam Guetz},
pdftitle={Cluster rank and finite type from the endpoints of standard BCFW diagrams}}
\newcommand{\head}[1]{\newpage\refstepcounter{section}%
\pdfbookmark[1]{\thesection. #1}{s\thesection}%
{\fontsize{19}{23}\selectfont\sffamily\bfseries{\color{sea}\thesection\quad}#1\par}\vspace{3pt}}
\newcommand{\tbl}[2]{\refstepcounter{table}\label{#1}{\small\sffamily\bfseries\color{sea}Table \thetable.\enspace #2\par}\nopagebreak}
\newcommand{\code}[1]{\texttt{\small #1}}

\newcommand{\Gr}{\operatorname{Gr}}

\newcommand{\subh}[1]{\par\vspace{5pt}{\large\bfseries\sffamily\color{sea}#1\par}\nopagebreak}
\newcommand{\term}[1]{\textbf{\color{sea}#1}}
\newcommand{\G}{\operatorname{Gr}}
\newcommand{\et}{\widetilde E_7}
\newcommand{\tagref}[2]{\hyperlink{#1}{[#2]}}
\newcommand{\src}{\tagref{src}{1}}
\newcommand{\fz}{\tagref{fz}{2}}
\newcommand{\example}[4]{%
\begin{tikzpicture}[x=.47cm,y=.48cm]
\draw[slate,thin] (1,0)--(10,0);
\foreach \i in {1,...,10}{
\fill[slate] (\i,0) circle (1.05pt);
\node[below,font=\scriptsize] at (\i,-.06){\i};}
\foreach \a [count=\j] in {#1}{
\pgfmathsetmacro{\h}{4.15-.77*\j}
\pgfmathsetmacro{\b}{8.94-.18*\j}
\draw[sea,thick] (\a+.5,0) .. controls (\a+.5,\h) and (\b,\h) .. (\b,0);}
\node[font=\sffamily\small\bfseries] at (5.5,3.15){#2};
\node[font=\small] at (5.5,-1.25){$#3$};
\node[font=\small,text=rust] at (5.5,-2.05){$#4$};
\end{tikzpicture}}
\newcommand{\hot}[1]{{\color{rust}\bfseries #1}}
\tikzset{bcfwedge/.style={draw=ink,line width=.7pt},bcfwmark/.style={draw=rust,line width=1.6pt},
 nodei/.style={draw=ink,circle,fill=white,inner sep=1pt,minimum size=12pt,font=\sffamily\scriptsize},
 lab/.style={font=\sffamily\scriptsize,text=slate}}
\newcommand{\hexcoords}{%
\foreach \j in {0,...,5}{\coordinate (p\j) at ({240-60*\j}:1.05);}
\fill[sea!5] (p0)--(p1)--(p2)--(p3)--(p4)--(p5)--cycle;
\draw[bcfwedge] (p0)--(p1)--(p2)--(p3)--(p4)--(p5)--cycle;
\draw[sea,line width=2pt] (p0)--(p5);}
\newcommand{\hexsample}[3]{%
\begin{tikzpicture}[x=1cm,y=1cm]
\path[use as bounding box] (-1.83,-1.78)rectangle(1.83,1.54);
\hexcoords
#3
\foreach \j in {0,...,5}{\fill[ink] (p\j) circle(1.2pt);}
\node[lab] at (0,1.30){$q=#1$};
\node[font=\bfseries\sffamily\small,text=ink] at (0,-1.40){#2};
\end{tikzpicture}}

\title{Cluster rank and finite type from the endpoints of standard BCFW diagrams}
\author{Adam Guetz\\Learned Response Labs}
\date{December 20, 2026}
\makeatletter
\newcommand{\byline}{{\sffamily\color{slate}\textbf{Adam Guetz}\quad
 Learned Response Labs\hfill\@date\par}}
\makeatother
\begin{document}\color{ink}\raggedbottom
\pdfbookmark[0]{Cluster rank and finite type from the endpoints of standard BCFW diagrams}{title}
{\fontsize{22}{25}\selectfont\sffamily\bfseries
Cluster rank and finite type from the\\endpoints of standard BCFW diagrams\par}
\vspace{3pt}\byline
\label{sec:introduction}
\medskip
\term{Abstract.} In a standard $m=4$ BCFW diagram, each contact of two chords
contributes one or two vertices to the principal quiver. For any number of chords,
opening gaps in a fixed nesting forest takes induced subquivers. Polygon dissections
give the joint contact count. For a uniform diagram the rank $R$ comes from two hypergeometric draws.
As $k\to\infty$ with $k/n\to\rho$, $R/k\to4\rho-\rho^2$ in mean square.
At positive density the probability of infinite type tends to one.
Through four chords, 22 mutation certificates show that infinite type occurs exactly when
\textbf{four chords share an end and at least two successive start gaps equal one}.
At five chords rank eight can be finite or infinite. For larger forests, minimal
sets of contacts forcing infinite type can be arbitrarily large.

\subh{The endpoint test}
The seed construction of \src\ specifies variables and exchange rules.
How much can we read directly from the chords? The key is that the forest
fixes a maximal quiver. Opening gaps simply deletes vertices.
Take $k\ge0$ and $n\ge k+4$. Write the chords by increasing start
as $(a_i,a_i+1,c_i,c_i+1)$, with $1\le a_i$, $a_i+1<c_i$, $c_i+1<n$,
distinct starts and no $a_i<a_j<c_i<c_j$. Put
\[
 A=\{a_i\},\quad C=\{c_i\},\quad
 s=\#\{a\in A:a+1\in A\},\quad h=|A\cap C|.
\]
\term{Theorem 1 (rank and recognition).}\label{thm:recognition}
For every $k$, counting distinct mutable domino functions, the cluster rank is
\[
\boxed{\displaystyle r=2(k-|C|)+s+h.}
\]
\textbf{For $0\le k\le4$} the following table decides finite cluster type.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Rank & Principal type & Recognition from the diagram\\
\midrule
$0$--$7$ & Finite (rank zero is rigid) & All remaining cases\\
$8$ & Affine $\et$ & $k=4,\ |C|=1,\ s=2$\\
$9$ & Full $\G(4,8)$ principal type & $k=4,\ |C|=1,\ s=3$\\
\bottomrule
\end{tabular}
\end{center}
Both exceptional rows have infinitely many cluster variables. The full case
has a finite \emph{mutation class of quivers} \tagref{fraser}{4}.

\begin{center}
\example{1,3,5,6}{Finite}{A=\{1,3,5,6\}}{s=1,\ r=7}\hfill
\example{1,2,4,5}{Affine}{A=\{1,2,4,5\}}{s=2,\ r=8}\hfill
\example{1,2,3,4}{Full}{A=\{1,2,3,4\}}{s=3,\ r=9}
\end{center}
{\small All three diagrams have $n=10$ and the same end segment $(8,9)$.
The curves land at slightly different points of that segment for legibility.}

\medskip
{\small\term{Reading guide.}
Sections~\ref{sec:corrected-seed}--\ref{sec:restriction} give the rank and restriction proofs.
Theorem~2 in Section~\ref{sec:counts} counts diagrams by rank.
Sections~\ref{sec:words}--\ref{sec:landmarks} finish the recognition proof.
Theorem~3 shows why bounded contact tests fail in general.
Appendices~\ref{sec:labels}--\ref{sec:flip} treat frozen coefficients separately.
External review is pending.}

\head{The boundary at five chords}\label{sec:boundary}
\term{Proposition 1.} For each $k\ge5$ and $n\ge3k-2$, two standard diagrams
can have the same cluster rank and opposite answers to finiteness.

\subh{Two diagrams at thirteen markers}
Write $(a,c)$ for the chord joining segments $(a,a+1)$ and $(c,c+1)$.
A shared end counts twice per repetition. Write $q=k-|C|$ for the
number of these repetitions and $p=s+h$ for the other contacts.
\[
\begin{array}{c@{\qquad}l@{\qquad}ccc}
&\text{Chords in start order}&p&q&r\\
\hline
 X&(1,11),(3,11),(5,11),(7,11),(9,11)&0&4&8\\
 Y&(1,7),(2,7),(3,7),(5,7),(8,10)&2&3&8
\end{array}
\]
\begin{center}
\begin{tikzpicture}[x=.55cm,y=.64cm]
\foreach \j/\t in {0/X,1/Y}{
\begin{scope}[xshift=\j*8.55cm]
\draw[slate!65] (1,0)--(13,0);
\foreach \i in {1,...,13}{\fill[slate] (\i,0) circle(1pt);
\node[below,font=\scriptsize] at (\i,-.06){\i};}
\node[font=\bfseries\sffamily,text=ink] at (7,3.38) {\t};
\end{scope}}
\foreach \a [count=\j] in {1,3,5,7,9}{
\pgfmathsetmacro{\h}{4.41-.72*\j}
\pgfmathsetmacro{\b}{12-.16*\j}
\draw[sea,thick] (\a+.5,0) .. controls (\a+.5,\h) and (\b,\h) .. (\b,0);}
\begin{scope}[xshift=8.55cm]
\foreach \a [count=\j] in {1,2,3,5}{
\pgfmathsetmacro{\h}{4.53-.88*\j}
\pgfmathsetmacro{\b}{7.98-.18*\j}
\draw[rust,thick] (\a+.5,0) .. controls (\a+.5,\h) and (\b,\h) .. (\b,0);}
\draw[rust,thick] (8.5,0)..controls (8.5,1.2) and (10.5,1.2)..(10.5,0);
\end{scope}
\end{tikzpicture}
\end{center}
\term{Proof.} Number surviving vertices from one by chord, then by
alpha, beta, delta and epsilon, denoted by $a,b,d,e$ in quivers.
The contact rules of Section~\ref{sec:restriction} give the orders below.
Apply the mutation formula of Section~\ref{sec:words} from left to right
without renumbering. Each digit in a word is a pivot, and $ij$ in the
last column means $i\to j$.
\begin{center}\small
\begin{tabular}{@{}clll@{}}
\toprule
 & Vertices & Word & All final arrows\\
\midrule
$X$ & $d_1,e_1,d_2,e_2,d_3,e_3,d_4,e_4$ & \texttt{274865121} & \texttt{16 21 42 52 53 76 87}\\
$Y$ & $a_1,d_1,e_1,a_2,d_2,e_2,d_3,e_3$ & \texttt{613245} & \texttt{17 25 32 45 56 61 83}\\
\bottomrule
\end{tabular}
\end{center}
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
\foreach \i/\x/\y in {3/0/0,5/1/0,2/2/0,1/3/0,6/4/0,7/5/0,8/6/0,4/2/1}{
\node[nodei,draw=sea] (n\i) at (\x,\y){\i};}
\foreach \i/\j in {1/6,2/1,4/2,5/2,5/3,7/6,8/7}{\draw[sea,->,thick] (n\i)--(n\j);}
\node[font=\small,text=sea] at (3,-.69) {$E_8$\quad arms $1,2,4$};
\begin{scope}[xshift=8.55cm]
\foreach \i/\x/\y in {8/0/0,3/1/0,2/2/0,5/3/0,6/4/0,1/5/0,7/6/0,4/3/1}{
\node[nodei,draw=rust] (m\i) at (\x,\y){\i};}
\foreach \i/\j in {1/7,2/5,3/2,4/5,5/6,6/1,8/3}{\draw[rust,->,thick] (m\i)--(m\j);}
\node[font=\small,text=rust] at (3,-.69) {$\widetilde E_7$\quad arms $1,3,3$};
\end{scope}
\end{tikzpicture}
\end{center}
The arm lengths identify a finite and an affine tree \fz, \S9.
Equivalently, in $2I$ minus adjacency, eliminating an arm of length $j$
subtracts $j/(j+1)$ at the center. The remaining diagonals are $1/30$
and zero. The first starting quiver also occurs in \tagref{bgz}{9}, Example~1.6.

\subh{Adding isolated chords}
Write $k=5+t$. To each diagram append $(12+3j,14+3j)$ for $0\le j<t$.
These new roots have no contact, either with the original chords or with
each other. They require at most $13+3t=3k-2$ markers and contribute
no mutable vertex. Both principal matrices are unchanged.\hfill$\square$

\head{The principal seed of a tile}\label{sec:corrected-seed}

A standard Britto--Cachazo--Feng--Witten (BCFW) diagram determines a tile
of the $m=4$ amplituhedron and a seed obtained by freezing variables in
a Grassmannian seed \src, Theorem~10.10. Can one see directly from the
diagram whether mutation gives only finitely many cluster variables?
Two issues arise. Several labels can name the same function, and the
arrows depend on which chords touch. We first settle the multiplicities,
then show that opening a gap only deletes vertices and their incident arrows.

\subh{Chords and contacts}
Use Definition~7.7 of \src. Abbreviate a chord $(a_i,b_i,c_i,d_i)$ by
$(a_i,c_i)$, with $b_i=a_i+1$ and $d_i=c_i+1$. Marker $n$ lies beyond all
four labels of every chord. The intervals $[a_i,c_i]$ have disjoint
interiors or are nested. Number them by increasing start, independently of
the numbering in the source. They form an ordered forest, with direct
containment giving the child relation. Roots are siblings, as are children
of the same node.

A child $j$ of $i$ is \emph{sticky} if $a_j=a_i+1$ and \emph{same-end} if
$c_j=c_i$. Successive siblings $i,j$ from left to right are \emph{head-to-tail}
if $c_i=a_j$. All three refer to endpoint segments. Each end segment is
specified by its first label $c_i$.

\begin{center}
\begin{tikzpicture}[x=.77cm,y=.67cm]
\draw[slate] (1,0)--(10,0);
\foreach \i in {1,...,10}{
 \fill[slate] (\i,0) circle(1.2pt);
 \node[below,font=\scriptsize] at (\i,-.05){\i};}
\draw[sea,very thick] (1.5,0) .. controls (1.5,3.0) and (8.68,3.0) .. (8.68,0);
\draw[rust,thick] (2.5,0) .. controls (2.5,1.5) and (4.36,1.5) .. (4.36,0);
\draw[rust,thick] (4.64,0) .. controls (4.64,1.5) and (8.32,1.5) .. (8.32,0);
\node[font=\small,text=sea] at (5.1,1.85) {$1$};
\node[font=\small,text=rust] at (3.43,.62) {$2$};
\node[font=\small,text=rust] at (6.48,.62) {$3$};
\begin{scope}[shift={(13.75,.3)}]
\draw[bcfwedge] (-1.25,0)--(0,1.6)--(1.25,0);
\foreach \i/\x/\y in {1/0/1.6,2/-1.25/0,3/1.25/0}
 \node[nodei] at (\x,\y){\i};
\end{scope}
\end{tikzpicture}
\end{center}
{\small In $(1,8),(2,4),(4,8)$ the first child is sticky, the last shares
the outer end, and the two children meet at segment $(4,5)$.
The choice of child will matter in the exchange relation for epsilon.}

\subh{Which appearances are mutable?}
The five domino functions per chord belong to the homogeneous coordinate
ring of the affine cone over $\G(4,n)$. We take the following rules from
\src, Definitions~9.1, 10.4 and~10.8.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Appearance & Condition for mutability\\
\midrule
$\bar\alpha_i$ & $i$ has a sticky child\\
$\bar\beta_i$ & $a_i\in C$ or $i$ is a sticky same-end child\\
$\bar\gamma_i$ & Never\\
$\bar\delta_i,\bar\epsilon_i$ & $i$ has a same-end child\\
\bottomrule
\end{tabular}
\end{center}
For a sticky same-end child $j$ of $i$ one has
$\bar\beta_j=\bar\alpha_i$ (\src, Remarks~9.2 and~10.5).
If there are $t$ such pairs then the $5k$ appearances give $5k-t$ distinct
functions \tagref{cluster}{8}, \S6, just before Proposition~6.1. The pairs
are disjoint and account for the whole deficit. We keep the alpha in each.
The next section gives a direct way to recover each mutable representative.

\subh{What is being classified?}
The principal matrix has one row and column per distinct mutable variable.
Its size $r$ is the cluster rank. Finite type means finitely many cluster
variables, a property of this matrix \fz. Empty matrices are rigid.
We compare frozen dominoes separately in Appendix~\ref{sec:flip}. Other
frozen variables in the ambient cluster may vary between diagrams.

\head{Separating the mutable functions}\label{sec:separation}
\term{Lemma 1 (mutable coincidences).}
Within one standard diagram, two distinct mutable appearances give the same
function precisely for the sticky same-end pairs above. Equality is taken
before any specialization of the columns.

\term{Proof.}
Remove the child beta in each stated pair. A remaining mutable beta has
$a_i\in C$, so it cannot be sticky. Indeed, a chord ending at the later
of two consecutive starts would begin strictly before the earlier start
and cross the chord beginning there.

Scale the columns of a $4\times n$ matrix independently. Each maximal
minor picks up one copy of each of its four column scalars. In a chain
polynomial every split pair supplies one index to each of its adjacent
factors in either order (\src, Definitions~3.5 and~3.9). Thus all terms
have the same column multidegree. Write it as a sorted list
$w_1,\ldots,w_{4t}$, keeping repetitions. The cluster functions are nonzero,
so equal functions have equal lists. We recover the representative from
this list and the diagram.

\subh{If the terminal marker occurs}
In \src, Notation~9.3 and Theorem~9.4, a plain upward continuation contributes
$n$ and the four endpoints of each selected ancestor. Moving outwards,
skip an ancestor when its end segment repeats the preceding pair. Otherwise
use its two start and two end labels. The modified continuation is plain on a
nonsticky chord, while on a sticky chord it contributes the preceding start
label, with a minus sign on the function. Alpha uses the plain rule. Every remaining mutable beta is nonsticky,
so its tilde is plain. The possibilities with $n$ are
\begin{center}\small
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}lll@{}}
\toprule
Function & Initial triple & $(w_{2t-1},w_{2t})$\\
\midrule
$\bar\alpha_i$ & $b_i,c_i,d_i$ & $b_i,c_i$\\
$\bar\beta_i$ & $a_i,c_i,d_i$ & $a_i,c_i$\\
$\bar\delta_i$ on a nonsticky chord & $a_i,b_i,c_i$ & $a_i,b_i$\\
\bottomrule
\end{tabular}
\end{center}
Each of the $t-1$ selected ancestors contributes two indices at most $a_i$
and two at least $c_i$. This gives the displayed pair even at ties.

A chord with a child spans at least three units. A mutable alpha therefore
has $c_i-b_i\ge2$, and every beta has $c_i-a_i\ge2$. A gap of one
in the displayed pair identifies a delta and its start. Otherwise the pair
determines the start within each of the two remaining kinds. An alpha and
a beta could agree only if $b_i=a_j$ and $c_i=c_j$. There is no intervening
start, so $j$ is a sticky same-end child of $i$. Its beta was removed.

\subh{If the terminal marker is absent}
Here $t=1$ in both cases. Epsilon is the single minor
$\Delta_{a_i b_i c_i d_i}$. For a sticky delta the tilde replaces the
\emph{entire} continuation by the preceding start $a_i-1$ with a minus sign. No ancestor block remains. Thus the complete sorted lists are
$(a_i,b_i,c_i,d_i)$ and $(a_i-1,a_i,b_i,c_i)$ respectively.
The gap $w_3-w_2$ is at least two for a mutable epsilon since $i$ has
a same-end child. For the delta it is one. We recover the kind and start,
proving distinctness. The initial equalities come from Remark~9.2.\hfill$\square$

\term{Example.}
At $n=9$ take $(1,7),(2,5),(3,5),(5,7)$. The alpha at start 2 has
weight $(1,2,\mathbf{3},\mathbf{5},6,7,8,9)$. Positions 3 and 4 also
suggest the beta at start 3. These are the same variable.
Appendix~\ref{sec:labels} gives a different, frozen function with that weight.

\head{The contacts that contribute to rank}\label{sec:contacts}
\term{The forest.}
Draw each chord as the interval from its start segment to its end segment,
using the segment's left label as its coordinate. Intervals are nested or have disjoint
interiors. Use the minimal strict container to define each child. The increasing start order is preorder in this plane forest. Number
the chords in that order.

\term{The events.}
Record $a_i$ on entering node $i$ and $c_i$ on leaving it in a depth-first traversal.
Write S for entry and T for exit. Children are visited left to right.
At a tie a descendant closes before its ancestor, and a closing event precedes
an opening event. The labels of the resulting $2k$ events are weakly increasing.

\begin{center}\small
\begin{tabular}{@{}clcl@{}}
\toprule
Events & Geometric meaning & Minimum increment & Vertices at equality\\
\midrule
$\mathrm{S}_i\mathrm{S}_j$ & First child $j$ & 1 & $a_i^*$\\
$\mathrm{T}_i\mathrm{S}_j$ & Next sibling $j$ & 0 & $b_j^*$\\
$\mathrm{T}_j\mathrm{T}_i$ & Last child $j$ & 0 & $d_i^*,e_i^*$\\
$\mathrm{S}_i\mathrm{T}_i$ & Leaf $i$ & 2 & None\\
\bottomrule
\end{tabular}
\end{center}
Here $a_i^*,b_i^*,d_i^*,e_i^*$ denote the vertices of
$\bar\alpha_i,\bar\beta_i,\bar\delta_i,\bar\epsilon_i$, respectively.
A strictly larger increment contributes no vertex at that position.

\subh{Why the table counts each quotient vertex once}
By \src, Definition 10.4, Remark 10.5 and Definition 10.8, a sticky child
makes its container's alpha mutable. Consecutive starts force nesting since
$a_i+1<c_i$ and a crossing is forbidden. There is no room for an intervening
start, so the sticky child is first. Count these $s$ pairs by the later start
$a+1$ in each pair.

Each start on an end segment follows an exit at the same label. If several
chords end there, the last such exit is the outermost of them and is the immediate
left sibling. This gives exactly $h$ betas. A start $a+1$ following a start $a$
cannot be an end label. A chord ending at $a+1$ would have to start strictly before
$a$ and cross the chord starting at $a$. The other mutable beta appearances,
from sticky same-end children, are precisely aliases of the corresponding alphas.
They add no vertex. In particular $s+h\le k-1$ for $k>0$, since the first start
has neither property.

Chords with a given end form a chain. Every intervening container has the
same end. Consecutive members give a node and its last child, contributing
two vertices per link. There are $k-|C|$ links, proving the formula. For $k=0$
the empty seed has rank zero. For $k\le3$ the rank is at most six. At $k=4$
two or more end segments give $r\le7$, while one end gives $r=6+s$.

\subh{The apparent fourth variable}
Take $(1,2,4,5)$ and $(2,3,4,5)$ at $n=6$. The beta of chord 2 equals the
alpha of chord 1. In order $(a_1^*,d_1^*,e_1^*)$ the quiver and its matrix are
\[
a_1^*\longrightarrow e_1^*\longrightarrow d_1^*,
\qquad B=\begin{pmatrix}0&0&1\\0&0&-1\\-1&1&0\end{pmatrix}.
\]
Four appearances thus give cluster rank three and linear rank two.
The three weights are $(2,4,5,6)$, $(1,2,4,6)$ and $(1,2,4,5)$, in matrix order.

\head{One quiver for each forest}\label{sec:restriction}
In quiver formulas abbreviate $a_i^*,b_i^*,d_i^*,e_i^*$ by $a_i,b_i,d_i,e_i$ respectively. The convention is $B_{uv}=1$ for a single arrow $u\to v$.

\term{Construction.}
First set every event increment to its minimum. This gives a valid diagram
(Section~\ref{sec:polygon}). Each nonleaf $i$ then has $a_i,d_i,e_i$, and each nonfirst sibling
$j$ has $b_j$. Include root siblings in this rule. Form the following arrows,
skipping any with an absent endpoint. For $i$ with first child $f$ and last child
$\ell$, draw
\[
\begin{array}{ll}
 a_i\to a_f,\quad e_f\to a_i, & a_i\to e_i\quad\text{only if } f=\ell,\\[2pt]
 e_i\to d_i,\quad d_i\to d_\ell,\quad d_\ell\to e_i,\quad e_i\to e_\ell .
 \end{array}
\]
For successive siblings $i,j$, draw $b_j\to a_j$ and $b_j\to d_i$.

\term{Lemma 2 (restriction).}
For any $k$, keep just the vertices in the equality
column of Section~\ref{sec:contacts} for the given increments. The resulting \emph{induced} quiver is the principal quiver of
the diagram.

\term{Proof.}
Here is the complete list of exchange monomials from \src,
Lemma~10.13 (pp.~56--57). The first column of factors is incoming.
Brackets mark conditional factors. Let $p$ be the immediate container of $i$,
and $u,j$ its immediate left and right siblings, when present.
\begin{center}\small
\renewcommand{\arraystretch}{1.13}\setlength{\tabcolsep}{9pt}
\begin{tabular}{@{}llll@{}}
\toprule
Rule & Pivot & Incoming & Outgoing\\
\midrule
R1 & $\bar\alpha_i$ & $[\bar\beta_i]\,\bar\epsilon_f[\bar\alpha_p]$
                    & $\bar\alpha_f[\bar\epsilon_i]$\\
R2 & $\bar\beta_i$ & $\bar\gamma_u$ & $\bar\alpha_i\bar\delta_u$\\
R3a & $\bar\delta_i$ & $\bar\gamma_\ell\bar\epsilon_i[\bar\delta_p][\bar\beta_j]$
                      & $\bar\gamma_i\bar\delta_\ell[\bar\epsilon_p]$\\
R3b & $\bar\epsilon_i$ & $\bar\delta_\ell[\bar\alpha_i][\bar\epsilon_p]$
                        & $\bar\delta_i\bar\epsilon_\ell[\bar\alpha_p]$\\
\bottomrule
\end{tabular}
\end{center}
R1 requires a sticky $f$, R2 a left contact and both R3 rules a same-end
$\ell$. This covers each pivot once by Lemma~1 and Section~\ref{sec:contacts}.
Drop frozen factors, including all gammas.

In R1 omit $\bar\beta_i$ exactly when $i$ is sticky and same-end to $p$.
Then $\bar\alpha_p$ already occurs. Otherwise $\bar\beta_i$ survives only
at a left contact. The only other beta factor, $\bar\beta_j$ in R3a,
requires a right contact of $i$ with $j$. Neither contact beta can be
sticky. Thus identification never doubles an exponent. R2 gives exactly
the sibling arrows with surviving endpoints.

In either column, $\bar\alpha_p$ requires a sticky link to $p$, equivalently
$i$ first and $a_p$ present. Likewise $\bar\delta_p,\bar\epsilon_p$ require
$i$ last and $d_p,e_p$ present. In R1 retain $\bar\epsilon_i$ exactly if
$f$ shares the end. In R3b retain $\bar\alpha_i$ exactly if $\ell$ is sticky.
Both give $a_i\to e_i$ precisely when $f=\ell$ and both endpoints survive.
All remaining factors are unconditional, giving exactly the asserted
restriction.\hfill$\square$

\subh{Why the choice of child matters}
Take $(1,2,8,9)$, $(2,3,4,5)$ and $(4,5,8,9)$ with $n=10$. Their forest is
$011$. The first child is sticky, while the last shares the end. Consequently
$a_1$ and $e_1$ both survive, but the arrow $a_1\to e_1$ is absent. The
sibling contact contributes $b_3$. The only principal arrow is $e_1\to d_1$,
so this is $A_1^2\times A_2$. Deciding the R3b factor from the existence of
\emph{any} sticky child would include an extra factor here.

\subh{Why restriction suffices}
Finite cluster type passes to principal submatrices. A mutation sequence using
retained indices restricts to the same sequence on the submatrix by the entry
formula in Section~\ref{sec:words}. Hence the bound $|B_{ij}B_{ji}|\le3$ at every seed passes
to the submatrix, and \fz, Theorem 1.8 applies. In particular we need only
verify finite type on a covering list of larger quivers.

\head{Counting diagrams by rank}\label{sec:counts}
A hexagon has 14 triangulations, 21 dissections with two diagonals,
nine with one and one with none. These four numbers give every rank count
for standard four-chord diagrams, for any ambient size.

\subh{Two kinds of contact}
Take $k\ge1$, $n\ge k+4$. Write each chord $(a,a+1,c,c+1)$ as $(a,c)$,
where $1\le a$, $a+1<c$ and $c+1<n$. Starts are distinct and
$a_i<a_j<c_i<c_j$ is forbidden. For the sets of starts $A$ and ends $C$, let
\[
p=\#\{a\in A:a+1\in A\}+|A\cap C|,\qquad q=k-|C|.
\]
In the principal matrix, $p$ counts
single mutable vertices from sticky or head-to-tail contacts, and $q$ counts
same-end links, each worth two vertices. Thus $r=p+2q$. As before, the beta of a sticky same-end child is counted just once,
as the alpha of its container.

\term{Theorem 2 (joint count).\label{thm:counts}}
Let $F_{k,q}$ be the number of ways to draw $k-1-q$ noncrossing diagonals
in a convex $(k+2)$-gon with fixed vertices. For $0\le p,q\le k-1$, the
number of diagrams with these two statistics is
\[
\boxed{\displaystyle D_{k,n}(p,q)=F_{k,q}\binom{k-1}{p}\binom{n-k-2}{2k-p-q}.}
\]
Take a binomial coefficient to be zero if its lower index exceeds its upper
index. To count one rank, sum over the cells with $p+2q=r$.
For $k=1,2,3$ the rows of $F$ in increasing $q$ are $(1),(2,1),(5,5,1)$.

\begin{center}
\hexsample{0}{14 ways}{\draw[bcfwmark] (p0)--(p2) (p0)--(p3) (p0)--(p4);}\hfill
\hexsample{1}{21 ways}{\draw[bcfwmark] (p0)--(p2) (p0)--(p4);}\hfill
\hexsample{2}{9 ways}{\draw[bcfwmark] (p1)--(p4);}\hfill
\hexsample{3}{1 way}{}
\end{center}

\subh{At four chords and seventeen markers}
\begin{center}\small
\renewcommand{\arraystretch}{1.1}\setlength{\tabcolsep}{13pt}
\begin{tabular}{@{}crrrrr@{}}
\toprule
$q$ & $F_{4,q}$ & $p=0$ & $p=1$ & $p=2$ & $p=3$\\
\midrule
0&14&2,310&13,860&19,404&6,468\\
1&21&6,930&29,106&29,106&6,930\\
2&9&4,158&12,474&8,910&1,485\\
3&1&462&990&\hot{495}&\hot{55}\\
\bottomrule
\end{tabular}
\end{center}
At four chords Theorem~1 puts the two exceptional types in the last two cells.
For any $n\ge8$ they give $3\binom{n-6}{3}$ affine $\widetilde E_7$ diagrams
and $\binom{n-6}{2}$ full $\mathrm{Gr}(4,8)$ diagrams.
The other cells total 142,593 here. The type interpretation uses the
certificates in Section~\ref{sec:words}. The counting formula needs only the endpoints.

\head{Why a polygon appears}\label{sec:polygon}
\term{1.\ Record the gaps.}
Traverse the nesting forest depth first, left to right, recording starts on
entry (S) and ends on exit (T). At ties, close inner chords first and finish all
exits before opening a chord. Let $L$ denote the number of leaves.

\begin{center}\small
\setlength{\tabcolsep}{9pt}\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}lrrl@{}}
\toprule
Events & Number & Minimum gap & At the minimum\\
\midrule
SS, first child & $k-L$ & $1$ & One contribution to $p$\\
TS, next sibling & $L-1$ & $0$ & One contribution to $p$\\
TT, last child exit & $k-L$ & $0$ & One contribution to $q$\\
ST, leaf & $L$ & $2$ & No contact\\
\bottomrule
\end{tabular}
\end{center}

Every entry after the first contributes to one of the first two rows.
A tie across siblings counts once even after several tied exits.
Consecutive starts force nesting by noncrossing. Arbitrary gap increases
preserve the forest. Each subtree contains a leaf, so each chord spans
at least two units. Starts increase strictly and sibling interiors are disjoint.
The first start is at least 1 and the last exit at most $n-2$, giving
$n_0=1+(k-L)+2L+2=k+L+3$.

\term{2.\ Encode the same-end choices.}
Use the last root as the root of a binary tree. At each node put its last
child on the left and its previous sibling on the right, with a leaf in each
vacant place. Reading the sibling lists backwards recovers the forest.
This binary tree has $k+1$ leaves. Mark each internal left link whose
child shares the node's end. Contract all $q$ marked links in order.

\vspace{2pt}\par\centerline{%
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}
\draw[bcfwedge] (1.38,2.39)--(.48,1.43);
\draw[bcfwmark] (1.38,2.39)--(2.23,1.43)--(2.23,.42);
\foreach \x/\y/\t in {1.38/2.39/1,.48/1.43/2,2.23/1.43/3,2.23/.42/4}
\node[nodei] at (\x,\y){\t};
\node[lab] at (1.4,-.37){Shared ends};
\end{scope}
\begin{scope}[shift={(3.38,0)}]
\draw[bcfwedge] (2.1,2.39)--(3.52,.18)
(1.5,1.65)--(2.55,.92)--(2.95,.18) (2.55,.92)--(2.03,.18)
(.69,.92)--(.18,.18) (.69,.92)--(1.22,.18);
\draw[bcfwmark] (2.1,2.39)--(1.5,1.65)--(.69,.92);
\foreach \x/\y/\t in {2.1/2.39/1,1.5/1.65/3,.69/.92/4,2.55/.92/2}
\node[nodei] at (\x,\y){\t};
\foreach \x in {.18,1.22,2.03,2.95,3.52}{\fill[sea] (\x,.18) circle(2pt);}
\node[lab] at (1.84,-.37){Marked left edges};
\end{scope}
\begin{scope}[shift={(7.95,0)}]
\draw[bcfwedge] (0,.18)--(1.6,2.39)--(3.2,.18)
 (1.6,2.39)--(.8,.18) (1.6,2.39)--(2,1.15)--(1.6,.18)
 (2,1.15)--(2.4,.18);
\node[nodei] at (1.6,2.39){134};
\node[nodei] at (2,1.15){2};
\foreach \x in {0,.8,1.6,2.4,3.2}{\fill[sea] (\x,.18) circle(2pt);}
\node[lab] at (1.6,-.37){Contracted tree};
\end{scope}
\begin{scope}[shift={(13.37,1.30)}]
\hexcoords
\draw[bcfwmark] (p2)--(p4);
\foreach \j in {0,...,5}{
 \fill[ink] (p\j) circle(1.25pt);
 \node[lab] at ({240-60*\j}:1.32){\j};}
\node[lab] at (0,-1.67){One diagonal};
\end{scope}
\end{tikzpicture}}\vspace{4pt}\par
{\small For $(1,7),(2,4),(4,7),(5,7)$ the end shared by 1, 3 and 4 gives a
pentagon. Chord 2 gives a triangle spanning sides $(2,3)$ and $(3,4)$.
Their common edge is $(2,4)$ and the base is $(0,5)$. Here $p=3$, $q=2$, $r=7$.}

For the inverse, expand each internal vertex to a fully left-associated
binary tree on its $d$ ordered children, marking just the $d-2$ new internal links.
Each contracted component was a chain of left edges. The contracted
trees are the ordered dual trees of dissections
rooted at a fixed base edge. Internal vertices are regions, leaves are the
other boundary edges in order, and each proper internal subtree spans one
diagonal joining the endpoints of its boundary interval. These spans recover the dissection. A class of $j$ chords gives $j+1$ children and a region with $j+2$ sides.
The $k-q$ regions and $k-1-q$ diagonals give $F_{k,q}$ choices.

\term{3.\ Allocate the remaining space.}
Choose $p$ of the $k-1$ single contacts independently. The
$u=(k-1-p)+(k-L-q)$ missed contacts each require one extra unit.
Distribute $n-n_0-u$ further units among those $u$ gaps, the $L$ leaves
and the two outer gaps. Stars and bars gives
$\binom{n-n_0+L+1}{u+L+1}=\binom{n-k-2}{2k-p-q}$, independent of $L$.
A negative remainder gives no diagram. Traversal recovers every choice.

\term{Check.} Each forest with $L$ leaves permits $\binom{k-L}{q}$ ways
to mark the same-end contacts. For $k=4$ and $q=1$, the numbers of forests by leaf count give $1\cdot3+6\cdot2+6\cdot1+1\cdot0=21$, the number of
noncrossing pairs of hexagon diagonals.

\head{Summing the count}\label{sec:totals}
\subh{Recovering the Narayana number}
The marked-tree argument uses ordinary polygon dissections. Put $N=n-3$
and $d=k-1-q$. The Kirkman--Cayley formula
\tagref{polygon}{5}, Corollary~0.2 with $s=1$, gives
\[
 F_{k,k-1-d}=\frac{1}{d+1}\binom{k+d+1}{d}\binom{k-1}{d}.
\]
For fixed $q$, Vandermonde's identity gives
\[
 \sum_{p=0}^{k-1}\binom{k-1}{p}\binom{n-k-2}{2k-p-q}
 =\binom{N}{2k-q}=\binom{N}{k+1+d}
\]
after summing the remaining factors over $p$. Choosing the unmarked
objects first gives
\[
 \binom{N}{k+1+d}\binom{k+1+d}{d}
 =\binom{N}{k+1}\binom{N-k-1}{d}.
\]
Now $\binom{k-1}{d}/(d+1)=\binom{k}{d+1}/k$.
A second application of Vandermonde gives
\[
 \sum_{p,q}D_{k,n}(p,q)
 =\frac{1}{k}\binom{N}{k+1}\sum_{d=0}^{k-1}
  \binom{k}{k-1-d}\binom{N-k-1}{d}
 =\frac1N\binom{N}{k+1}\binom Nk .
\]
This recovers the known total in \src, p.~32. The empty diagram contributes
one at rank zero when $k=0$.

\subh{How often are there infinitely many variables?}
At $k=4$ the exceptional diagrams have $L=1$ and $n_0=8$. Every closing increment
between successive ends must be zero. For the full case all first-child increments
are one. Thus only the two outer gaps and the leaf length can absorb $n-8$
extra units. There are $\binom{n-6}{2}$ allocations. In the affine case choose
one of three first-child increments to enlarge, spend one unit on it and
distribute $n-9$ more among four positions. The two counts are
\[
 N_{\rm aff}(n)=3\binom{n-6}{3},\qquad
 N_{\rm full}(n)=\binom{n-6}{2},\qquad n\ge8.
\]
The finite count is the Narayana total minus these two terms.
For $n=8$ there is just the full square. For $n=9$ the split is
nine finite, three affine and three full.

\subh{A generating function for one forest}
With $U=z/(1-z)$, a forest with $L$ leaves contributes to $\sum_D z^{n(D)}y^{r(D)}$ the series
\[
  \frac{z^{k+L+3}}{(1-z)^{L+2}}(y+U)^{k-1}(y^2+U)^{k-L}.
\]
The two outer gaps and $L$ leaf lengths are free. Each other gap contributes
its vertices at the minimum, or a positive surplus counted by $U$.

\head{A partition hidden in the endpoints}\label{sec:partition}
\term{Proposition 2.} Put $N=n-3$. Standard diagrams with $k$ chords
correspond bijectively to noncrossing partitions of $[N]$ into $N-k$
blocks. An end used $j$ times gives a block of size $j+1$.

\term{Proof.} For each $(a,c)$ draw the edge $a\to c-1$ on $[N]$.
No start equals $c-1$, since a chord starting there would cross $(a,c)$.
Thus the components are stars pointing to their maxima, with isolated
points allowed. Each edge reduces the number of components by one.

If $x<y<z<w$ alternate between two blocks containing $x,z$ and $y,w$,
compare their maxima. If the first maximum is smaller, the spokes at
$x,y$ cross. Otherwise the spokes at $y,z$ cross. Either would force
crossing chords. Conversely, join each nonmaximum $a$ of a block of
maximum $b$ to segment $b+1$. A crossing would require $a<a'\le b<b'$
with $a'$ a nonmaximum in a different block. Then $a'<b$, contradicting
noncrossing. These constructions are inverse.\hfill$\square$

\begin{center}
\begin{tikzpicture}[x=.66cm,y=.6cm]
\foreach \j/\t in {0/X,1/Y}{
\begin{scope}[xshift=\j*8.3cm]
\draw[slate!50] (1,0)--(10,0);
\foreach \i in {1,...,10}{\draw[slate!70,fill=white] (\i,0) circle (2pt);
\node[below,font=\scriptsize] at (\i,-.07){\i};}
\node[font=\sffamily\bfseries,text=ink] at (5.5,3.2){\t};
\end{scope}}
\foreach \a in {1,3,5,7,9}{
\draw[sea,thick] (\a,0) .. controls (\a,{.39*(10-\a)}) and (10,{.39*(10-\a)}) .. (10,0);
\fill[sea] (\a,0) circle (2.3pt);}
\fill[sea] (10,0) circle(2.3pt);
\begin{scope}[xshift=8.3cm]
\foreach \a in {1,2,3,5}{
\draw[rust,thick] (\a,0)..controls (\a,{.64*(6-\a)}) and (6,{.64*(6-\a)})..(6,0);
\fill[rust] (\a,0) circle(2.3pt);}
\draw[rust,thick] (8,0) .. controls (8,1.1) and (9,1.1) .. (9,0);
\foreach \a in {6,8,9}{\fill[rust] (\a,0) circle(2.3pt);}
\end{scope}
\end{tikzpicture}
\end{center}
{\small The diagrams on page~\pageref{sec:boundary} become these two partitions.
Open circles are singletons. The common-end sizes are $5$ for $X$ and $4,1$ for $Y$.}

\subh{A second count}
There are $k$ nonmaxima and $k-q$ nonsingleton blocks. A nonmaximum
contributes to $p$ exactly when its immediate predecessor belongs to a nonsingleton
block. A preceding nonmaximum gives a sticky contact and a preceding
nonsingleton maximum gives a head-to-tail contact.

Delete the singletons. In the remaining partition a first block of size $j$
gives an ordered node with $j$ children. Recurse on the intervals after its
successive elements, including the terminal interval. Each other block
lies in one such interval. Empty intervals give leaves. Writing a block
element before each child reverses the construction. The $k+1$ leaves
and $k-q$ internal nodes give the same dissection count $F_{k,q}$
as before, cf.\ \tagref{pech}{10}.

Of the $2k-q+1$ gaps for reinserting singletons, distinguish those before
each nonmaximum except the first. Choose $p$ of these $k-1$ to stay
empty, pay a singleton into each of the others, and distribute the remaining
singletons among all permitted gaps. This gives
$\binom{k-1}{p}\binom{N-k+1}{2k-p-q}$ for every reduced partition.
Thus conditional on $q$, the distribution of $p$ is independent of its shape.
Deleting singletons can change contacts. Support compression in
Section~\ref{sec:support-ceiling} preserves them.

\subh{How many chords share each end?}
Let $b_j$ count the blocks of size $j$, including singletons. The Kreweras
formula \tagref{kim}{11}, (5), counts
$N!/((k+1)!\prod_j b_j!)$ partitions of this profile. A weak composition
of $k$ into $N-k$ slots with $b_j$ entries equal to $j-1$ has
$(N-k)!/\prod_j b_j!$ orderings. The ratio is constant.
Thus for a uniform diagram the \emph{unordered} end multiplicities have
the law of the positive parts of a uniform weak composition. For example,
at $k=6$, $n=11$ there are seven compositions into two slots.
Two of them put all six chords at one end.

\head{Two draws give the rank}\label{sec:law}
Choose a diagram uniformly with $1\le k\le n-4$. Write $P,Q,R$ for
its random values of $p,q,r$ and $N=n-3$. In $\mathrm{Hyp}(M,K,d)$,
sample $d$ of $M$ objects without replacement and count the members of
a distinguished set of size $K$.

\term{Corollary 1 (rank law).}
\[
\boxed{\displaystyle
 Q\sim\mathrm{Hyp}(N-1,k,k-1),\qquad
 P\mid Q=q\sim\mathrm{Hyp}(N,k-1,2k-q),\qquad R=P+2Q .}
\]
The second draw is defined on $\max(0,2k-N)\le q\le k-1$. Its support is
$\max(0,3k-q-N-1)\le p\le k-1$.

\term{Proof.} Before the second Vandermonde sum in
Section~\ref{sec:totals}, the terms of fixed $q$ give
\[
 \Pr(Q=q)=\frac{\binom{k}{q}\binom{N-k-1}{k-1-q}}
 {\binom{N-1}{k-1}},\qquad
 \Pr(P=p\mid Q=q)=
 \frac{\binom{k-1}{p}\binom{N-k+1}{2k-q-p}}{\binom{N}{2k-q}}.
\]
These are the two intersection laws.\hfill$\square$

\term{Sampler.} Choose independent uniform $(k-1)$-subsets $U,V$ of
$[N-1]$ and $[N]$. Put $q=|U\cap[k]|$, $p=|V\cap[2k-q]|$.
The second intersection exchanges the sample and marked set sizes,
preserving its law. Return $p+2q$. No diagram is required.

\begin{center}
\begin{tikzpicture}[x=.99cm,y=1cm]
\draw[slate,thin] (.37,0)--(9.63,0);
\def\rankbars{4/1/42,5/2/336,6/3/840,7/4/1400,8/5/1345,9/6/864,10/7/370,11/8/80,12/9/15}

\foreach \i/\x/\v in \rankbars{
\pgfmathsetmacro{\h}{\v/600}
\ifnum\i=8\def\shadebar{rust}\else\def\shadebar{sea}\fi
\fill[\shadebar] (\x-.31,0) rectangle (\x+.31,\h);
\node[font=\sffamily\scriptsize,above,text=\shadebar] at (\x,\h){\v};
\node[font=\small,below] at (\x,0){\i};}
\node[anchor=west,font=\sffamily\small,text=slate,align=left] at (10,.96){5 chords\\13 markers\\5,292 diagrams};
\node[font=\sffamily\scriptsize,text=slate] at (5,-.67){Cluster rank};
\end{tikzpicture}
\end{center}
{\small Both diagrams in Proposition~1 belong to the highlighted bar. The
histogram counts 1,345 diagrams of rank eight. Their types can differ.}

\subh{Mean and concentration}
The means are $\mathbb E Q=k(k-1)/(N-1)$ and
$\mathbb E[P\mid Q=q]=(k-1)(2k-q)/N$. Substitution gives
\[
 \boxed{\displaystyle\mathbb E R=
 \frac{k(k-1)(4n-k-13)}{(n-3)(n-4)}.}
\]
For the histogram above this gives $68/9$. In each sample of size $k-1$, the success indicators have nonpositive
pairwise covariance. Hence $\operatorname{Var}Q$ and
$\operatorname{Var}(P\mid Q=q)$ are at most $(k-1)/4$.
The slope of $\mathbb E[R\mid Q=q]$ is $2-(k-1)/N$. Total variance gives
$\operatorname{Var}R\le5(k-1)/4$. As $k\to\infty$ with $k/n\to\rho$,
$R/k$ therefore tends to $4\rho-\rho^2$ in mean square.

\head{The 22 mutation certificates}\label{sec:words}
Return to $k\le4$. A string records the immediate container of each node in preorder, with
0 for a root. Balanced parentheses on four pairs give 14 forests. Rows 1--13
cover every forest except the chain. For fewer nodes append singleton roots
and then delete the extra vertices, including any new sibling betas.

In the chain $0123$, a broken same-end link deletes $d_i,e_i$ together
(rows 14--16). Otherwise rank at most seven requires at least two missing
alphas (rows 17--19). Further deletions preserve finite type by
Section~\ref{sec:restriction}. Exactly one missing alpha gives rows 20--22.

Number the survivors by chord, then $a,b,d,e$. Read each word left to right
in these fixed one-based positions. At pivot $t$, negate row and column $t$
and elsewhere use
\[
 B'_{ij}=B_{ij}+[B_{it}]_+[B_{tj}]_+-[-B_{it}]_+[-B_{tj}]_+,\qquad [x]_+=\max(x,0).
\]
In the last column $ij$ means $i\to j$. A dash denotes the empty list.
\begin{center}\small
\setlength{\tabcolsep}{8pt}\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}llrl l@{}}
\toprule
Forest & Omit & Word & Target & All final arrows\\
\midrule
\csname @@input\endcsname rows.tex
\bottomrule
\end{tabular}
\end{center}
The first 19 final quivers are orientations of finite Dynkin forests. The last three
are trees with arm lengths $1,3,3$, hence affine $\et$.
For a tree, the underlying graph decides finite type by \fz, Theorems~1.5
and~1.8 and Propositions~9.2--9.3. A word supplies a positive certificate
by direct substitution. For instance, the final row has center 5 and arms
$5$--$4$, $5$--$2$--$3$--$8$ and $5$--$6$--$1$--$7$.

The undeleted chain contains each of the three affine starting quivers
as an induced subquiver. It too has infinitely many cluster variables.
The square on the next page identifies its principal matrix and completes
the proof of Theorem~1.

\head{The square and its one-vertex deletions}\label{sec:landmarks}
\term{The full case.} Put $\alpha,\epsilon,\delta$ from chord $i$ in row $i$
for $1\le i\le3$. The undeleted chain has an only child at each step.
Section~\ref{sec:restriction} gives six arrows to the right, six down and
four diagonally up and left. These are exactly the mutable arrows of the
rectangles quiver of $\G(4,8)$, with $X_{ij}$ the rectangle of height $i$
and width $j$ (\src, Definition~4.12 and Theorem~4.13, p.~15).
This identifies the principal quiver and finishes the recognition proof.
\hfill$\square$

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,
 v/.style={circle,draw=sea,inner sep=1pt,minimum size=20pt,fill=sea!4,
 text=ink,font=\small}, edge/.style={->,draw=ink,line width=.85pt}]
\foreach \name/\row/\col in {a/1/1,e/1/2,d/1/3,a/2/1,e/2/2,d/2/3,
 a/3/1,e/3/2,d/3/3}
 {\node[v] (v\row\col) at ({1.52*(\col-1)},{1.34*(3-\row)}) {$\name_{\row}$};}
\draw[rust,very thick] (v31) circle(12pt);
\foreach \i in {1,2,3}{
\draw[edge] (v\i1)--(v\i2);\draw[edge] (v\i2)--(v\i3);
\draw[edge] (v1\i)--(v2\i);\draw[edge] (v2\i)--(v3\i);}
\foreach \i/\j in {2/1,3/2}{
\draw[edge] (v\i2)--(v\j1);\draw[edge] (v\i3)--(v\j2);}
\node[lab] at (1.52,-.86){Full square, $a_3$ circled};
\begin{scope}[shift={(8.9,1.03)}]
\foreach \i/\x/\y in {7/-3.36/0,1/-2.24/0,6/-1.12/0,5/0/0,
 2/1.12/0,3/2.24/0,8/3.36/0,4/0/1.25}
 {\node[v] (t\i) at (\x,\y) {$\i$};}
\foreach \i/\j in {1/7,2/5,3/2,4/5,5/6,6/1,8/3}{\draw[edge] (t\i)--(t\j);}
\node[lab] at (0,-1.89){Delete $a_3$, renumber once, then mutate at \texttt{613245}};
\end{scope}
\end{tikzpicture}
\end{center}

\term{Four chords with a common end.}
The four-chord staircase
\begin{equation}\label{eq:gr48-diagram}
 D_{4,8}=\{(1,6),(2,6),(3,6),(4,6)\},\qquad n=8,
\end{equation}
has twelve mutable appearances and nine distinct mutables. At $n=8$ this
also accounts for all nine ambient mutable directions (\src, Theorem~10.10).
Scott's classification \tagref{scott}{3} agrees with the infinite type.
The diagram
\begin{equation}\label{eq:etilde-diagram}
 D_{\rm aff}=\{(1,7),(2,7),(3,7),(5,7)\},\qquad n=9,
\end{equation}
misses just $a_3$ in quiver notation. The diagram at right uses the order
\[
(a_1,d_1,e_1,a_2,d_2,e_2,d_3,e_3)
\]
before mutation. Let $H$ be the unoriented adjacency matrix of the resulting tree. Its Cartan companion and primitive null vector are
\begin{equation}\label{eq:etilde-cartan}
 M=2I-H,\qquad v=(2,3,2,2,4,3,1,1)^{\mathsf T},\qquad Mv=0 .
\end{equation}
Indeed $\operatorname{diag}(v)M\operatorname{diag}(v)$ is the graph Laplacian
with edge weights $v_i v_j>0$. Connectivity gives rank seven and determinant zero.
Every proper principal submatrix is positive definite. Direct expansion gives
$\det(xI-M)=x(x-4)(x-3)(x-2)^2(x-1)(x^2-4x+2)$.

\term{The three-chord staircase.}
\begin{equation}\label{eq:e6-diagram}
 D_{E_6}=\{(1,5),(2,5),(3,5)\},\qquad n=7 .
\end{equation}
Eight mutable appearances give six vertices. Mutating at \texttt{135} in chord order
$(a_1,d_1,e_1,a_2,d_2,e_2)$ gives arrows \mbox{\texttt{15 23 41 53 56}}, a tree with arms $1,2,2$,
hence type $E_6$.

\head{No fixed bound on forbidden contacts}\label{sec:obstruction}
For a fixed forest, call a set of contacts a \emph{witness} if keeping just
their vertices gives infinite type. Opening one gap deletes the single vertex
or pair in Section~\ref{sec:contacts}. By Lemma~2, any set containing a
witness also gives infinite type. Could one always find a small witness?

\term{Theorem 3 (unbounded minimal witnesses).} For each $\ell\ge2$ there is a diagram on $\ell+5$
chords with $\ell+4$ contacts. It has infinite type, but opening any one
of its contact gaps gives finite type.

\term{Proof.} A chain of $t$ shared-end links alone has the quiver on
$d_1,e_1,\ldots,d_t,e_t$ with arrows backwards at distance one and
forwards at distance two. This is Example~1.6 of \tagref{bgz}{9}.
Call it a strip. It is finite exactly for $t\le4$. In particular six chords
at a common end force infinite type, by restriction.

Take two root subtrees. The left is $(1,7),(3,7),(5,7)$. For the right,
put $b=\ell+6$, $c=b+6$ and take the chain
\[
 (7+j,c+\ell-1-j)\quad(0\le j\le\ell-2),\qquad
 (b,c),\ (b+2,c),\ (b+4,c).
\]
Take $n\ge2\ell+13$. There are two shared-end links within each triple,
one head-to-tail contact at 7 and $\ell-1$ sticky links leading to $(b,c)$.
All previous right ends decrease strictly. The graph consists of two
four-vertex strips joined by a path of $\ell$ single vertices, the beta
at 7 followed by the $\ell-1$ alphas.

\begin{center}
\begin{tikzpicture}[x=.92cm,y=.81cm,>=stealth]
\foreach \side in {L,R}{
\def\set{1/2.6/.71/d/1,2/1.3/1.55/e/1,3/1.3/-.13/d/2,4/0/.71/e/2}
\def\right{R}
\ifx\side\right
\def\set{1/12.4/1.6/d/1,2/11.1/.71/e/1,3/13.7/.71/d/2,4/12.4/-.18/e/2}
\fi
\foreach \i/\xx/\yy/\letter/\j in \set{
\node[nodei,draw=sea,minimum size=18pt] (\side\i) at (\xx,\yy){$\letter_{\j}$};}
\foreach \i/\j in {2/1,3/2,4/3,1/3,2/4}{\draw[sea,->,thick] (\side\i)--(\side\j);}
}
\foreach \j/\x in {1/4.05,2/5.45,3/6.85,4/8.25,5/9.65}{
\node[nodei,draw=rust,minimum size=17pt] (s\j) at (\x,.71){$s_{\j}$};}
\foreach \i/\j in {1/2,2/3,3/4,4/5}{\draw[rust,->,thick] (s\i)--(s\j);}
\draw[rust,->,thick] (s1)--(L1);
\draw[rust,->,thick] (R2)--(s5);
\end{tikzpicture}
\end{center}
{\small Here $\ell=5$, with local strip indices.
The first single touches the left $d_1$ and the last touches the right $e_1$.}

The only chordless cycles are oriented triangles. Thus
\tagref{bgz}{9}, Theorem~1.2 and Propositions~1.4--1.5, reduce finiteness
to positive definiteness of $2I$ plus adjacency. All positive edge entries
satisfy the triangle sign condition. On a strip of order $m$ denote this
matrix by $C_m$. The leading minors of $C_4$ are $2,3,4,4$.
The first two diagonal entries of $C_4^{-1}$ are both one, and those of
$C_2^{-1}$ are both $2/3$.

Eliminate the two positive definite strip blocks. The two endpoint diagonals
of the path drop to one. Alternating signs give the quadratic form
$\sum_{j=1}^{\ell-1}(x_j-x_{j+1})^2$, singular on constants.
Opening a single contact on the path sets that coordinate to zero, leaving
a positive definite form. Opening a shared-end link removes an attachment
or reduces its strip to order two. The form gains $x_j^2$ or $x_j^2/3$
at the affected endpoint, positive on nonzero constants. Any detached pair
is finite. The remaining chordless cycles are still oriented triangles.
This proves the claim.\hfill$\square$

{\small
\term{Recognition for a fixed forest.} In the maximal quiver take the induced
minimal 2-infinite diagrams \tagref{seven}{12}, \S8. Collect the contacts of each.
Retaining a whole pair preserves the copy. Every infinite quiver contains a
minimal one by deletion, so discarding supersets gives precisely the minimal
contact witnesses. Theorem~3 precludes a uniform size bound.\par}

\term{Corollary (positive density).} For uniform diagrams with $k/n\to\rho>0$,
the probability of finite type is $O(1/n)$.

\term{Proof.} Write $m=N-k$. If $k>5m$, six chords share an end and the strip
forces infinite type. Otherwise $m\ge N/6$. By Section~\ref{sec:partition},
the number $X$ of ends carrying at least six chords has the same law as the
number of parts at least six in a uniform weak composition of $k$ into $m$ parts.
For large $n$, subtracting six from one specified part gives probability
$p=\prod_{j=0}^5\frac{k-j}{N-1-j}\to\rho^6$. For two specified parts the
product runs to $11$, hence is at most $p^2$ by decreasing factors.
Thus $\operatorname{Var}X\le mp$ and finite type requires $X=0$, of
probability at most $1/(mp)$ by Chebyshev's inequality.\hfill$\square$

\head{Support reduction with a terminal marker}\label{sec:support-ceiling}

Through four chords rank decides finiteness but can leave the Dynkin product
undetermined. At $n=9$, $(1,3),(3,5),(5,7)$ gives two isolated betas
and type $A_1^2$. The diagram $(1,3),(3,7),(4,6)$ gives one beta with an
arrow to an alpha and type $A_2$. Both have rank two. For this finer
question a bounded set of diagrams suffices.

\term{Lemma 3 (sharp support bound).}\label{lem:support-ceiling}
Let $k\ge1$ and
$S=\bigcup_i\{a_i,b_i,c_i,d_i\}$. Any unused marker before $n$ can be
deleted. For $n>4k+1$ at least one exists. Iteration until none remains gives the unique
\emph{support core}, with $|S|+1$ markers. The upper bound $4k+1$ is sharp.

\term{Proof.}
There are only $4k$ endpoint appearances, and $n\notin S$. Delete any
$u\notin S\cup\{n\}$ by sending each retained $t$ to
$t-\mathbf 1_{\{t>u\}}$. The map is strictly increasing on retained labels,
preserves each pair of consecutive endpoints, and leaves a terminal marker
beyond the ends. The image is a standard diagram (\src, Remark~7.9).
The final map is the increasing relabeling of $S\cup\{n\}$, independent of
deletion order. Since the distinct starts satisfy $a_i\le n-4$ in every diagram, $|S|+1\ge k+4$ after compression.
The disjoint chords $(4j+1,4j+2,4j+3,4j+4)$ for $0\le j<k$ fill the
first $4k$ markers and attain the upper bound.\hfill$\square$

\term{Corollary (transport).}\label{cor:type-transport}
Compression preserves the principal matrix up to simultaneous permutation.
Order and equality preserve the forest and the same-end and sibling tests.
Stickiness is the equality $b_i=a_j$ of two retained labels. No new contact
can appear. Lemmas 1 and 2 now give the same vertices and arrows. One
terminal marker must remain. Deleting marker 5 of $(1,2,3,4)$ at $n=5$
would leave an inadmissible end.

\term{Example.}
At $n=10$ the chords $(2,7),(3,7)$ use $2,3,4,7,8$. Retain these and 10.
The result is $(1,4),(2,4)$ at $n=6$, the path in Section~\ref{sec:contacts}.
Deleting just marker 1 reaches the ceiling 9, yet leaves gaps.

\begin{center}
\begin{tikzpicture}[x=1.15cm,y=.84cm]
\foreach \x/\y in {2/2,3/3,4/4,7/5,8/6,10/7}
  \draw[slate!55,->,>=stealth] (\x,1.71)--({\y+.68},.31);
\draw[slate!35] (1,2)--(10,2) (2.68,0)--(7.68,0);
\foreach \x in {1,5,6,9}{
 \node[draw=slate!45,text=slate!75,circle,font=\small,inner sep=1pt,minimum size=15pt,fill=white] at (\x,2){\x};}
\foreach \x in {2,3,4,7,8}{
 \node[draw=sea,fill=sea!5,circle,font=\small,inner sep=1pt,minimum size=15pt] at (\x,2){\x};}
\foreach \x in {1,2,3,4,5}{
 \node[draw=sea,fill=sea!5,circle,font=\small,inner sep=1pt,minimum size=15pt] at ({\x+1.68},0){\x};}
\node[draw=rust,text=rust,fill=white,font=\small] at (10,2){10};
\node[draw=rust,text=rust,fill=white,font=\small] at (7.68,0){6};
\node[lab,anchor=east] at (.34,2){Original};
\node[lab,anchor=east] at (.34,0){Core};
\end{tikzpicture}
\end{center}
{\small The five occupied markers survive. The boxed terminal marker survives
as well. The lighter labels have no image.}

\subh{How many cores?}
Both outer gaps must vanish. Each event at $t$ uses $t,t+1$, so all
increments are at most two, and this condition also suffices. Each first-child
gap has two choices, each sibling and closing contact three, and each leaf
one. Hence a forest with $L$ leaves gives $2^{k-L}3^{k-1}$ cores. Summing
over forests gives $3^{k-1}\sum_q F_{k,q}$, since the power of two counts
all choices of marked links. For $k=2,3,4$ this gives $9,99,1215$ cores.

\head{The exact type atlas}\label{sec:finite-table}

\term{Theorem 4 (classification by support, computer-assisted).}\label{thm:main}
For $0\le k\le4$ and $n\ge k+4$ the principal mutation type of every
standard diagram is given by the following procedure. For $k=0,1$ return
the rigid type. Otherwise compress the support, read its row in
\code{core\_atlas.csv} and take the listed Dynkin product, affine $\et$
or full $\G(4,8)$ type.

\term{Certificate argument.}
The small cases have no mutable contacts. Lemma~3 and transport reduce the
others to the cores. Balanced parentheses enumerate the forests, and the
allowed increments of Section~\ref{sec:support-ceiling} give each compressed
key exactly once. Construct the matrix by Lemma~2. For $r\le7$, \code{finite\_words.json} gives a word for every distinct labeled
matrix, indexed by size and the ordered list of arrows. In the 101 cases
the lengths $0,1,2,3,4$ occur $60,25,6,7,3$ times. Direct mutation
gives a forest. Each component is a path, or has a unique branch with arms
$(1,1,j)$ for $D_{j+3}$ or $(1,2,j)$ for $E_{j+4}$ with $j=2,3$ in the
latter case. The three affine cores use the last three words of Section~\ref{sec:words}.
The full square uses Section~\ref{sec:landmarks}.
\code{verify\_atlas.py} checks each row this way.\hfill$\square$

\tbl{tab:cores}{Support cores by principal type}
\begin{center}\small
\begin{tabular}{@{}crrrrr@{}}
\toprule
$k$ & Largest core size & Cores & Finite & Affine & Full\\
\midrule
2 &9 &9 &9 &0 &0\\
3 &13 &99 &99 &0 &0\\
4 &17 &1,215 &1,211 &3 &1\\
\bottomrule
\end{tabular}
\end{center}

\term{From cores to diagrams.}
Let $m=|S|$ and $f=|A\cup C|$, the number of distinct forced unit steps.
Among the $m-1$ interior gaps precisely $f$ must stay fixed. Distribute
$n-1-m$ unused markers among the other gaps and the two ends. A core
has $\binom{n-1-f}{m-f}$ embeddings if $n\ge m+1$, zero otherwise.
Appendix~\ref{app:type-table} splits the following counts by exact type. The 24 sizes
include three extra two-chord sizes above the ceiling.

\tbl{tab:census}{Diagram counts, summed over the indicated sizes}
\begin{center}\small
\begin{tabular}{@{}ccrrrr@{}}
\toprule
$k$ & Ambient $n$ & Diagrams & Finite & Affine & Full\\
\midrule
2 & $6$--$12$ & 714 & 714 & 0 & 0\\
3 & $7$--$13$ & 4,422 & 4,422 & 0 & 0\\
4 & $8$--$17$ & 268,125 & 266,420 & 1,485 & 220\\
\midrule
 & Total & 273,261 & 271,556 & 1,485 & 220\\
\bottomrule
\end{tabular}
\end{center}
All 251 cells of the joint count, including zeros, agree with the support
weights. The rank and exact type totals also agree at every size with a
direct enumeration using the exchange relations.

\head{Reading the certificates}\label{sec:certificates}
The programs below run with Python 3.9 or later and use only its
standard library. Run them in the \code{certificates} directory.

\subh{Checks through four chords}
\term{Recognition.} Run \code{python3 -B verify.py}.
The file \code{words.tsv} contains the 22 rows in Section~\ref{sec:words}.
The checker derives the maximal arrows from the forest, deletes the
indicated vertices, mutates the signed matrix and compares all resulting
arrows and tree types. It then checks that the rows and the full square
cover every compressed support through four chords.

\term{Exact labels.} Run \code{python3 -B verify\_atlas.py}.
The file \code{core\_atlas.csv} uses full four-marker chords ordered by
start. Each row records the core size, first occurrence, exact label,
original certificate method, seed digest, frequency and contact signature.
The checker regenerates the keys, reads the words for finite matrices,
applies the tests of Theorem~4 and compares each embedding count.
The digest identifies the earlier seed record. The mutation word supplies
the mathematical check of the label.

\term{Domino functions.} Run \code{python3 -B verify\_dominoes.py}.
Add \code{--witnesses FILE} with a new filename to save the ties and
per-edge witnesses. Each edge record names both diagrams, a side, a
letter indexed by the start, and a weight missing on the other side.
The first two entries are the ambient size and the number of chords.
The included \code{domino\_witnesses.json} uses the same format.

\subh{Counting without enumeration}
For example, \code{python3 -I ranks.py 4 17} evaluates Theorem~2 and
prints the counts by cluster rank. In increasing order from 0 to 9 they are
\[
(2310,13860,26334,35574,33264,19404,9372,2475,495,55).
\]
Their sum is 143,143. For any $k$, \code{rank\_law.py} calculates counts
and samples ranks by Corollary~1. Try \code{python3 -I rank\_law.py 5 13}.
Use \code{python3 -B check\_law.py} for the exact probability checks and
\code{python3 -B boundary.py} for both words in Proposition~1.

\subh{Checks on the construction}\label{sec:constructor}\label{sec:provenance}
For example, in Section~\ref{sec:contacts} set
$x=\bar\alpha_1=\bar\beta_2$, $d=\bar\delta_1$ and $e=\bar\epsilon_1$.
Here R1, R3a and R3b respectively give
\[
\begin{aligned}
 xx'&=\bar\beta_1\bar\epsilon_2+\bar\alpha_2 e,\\
 dd'&=\bar\gamma_2e+\bar\gamma_1\bar\delta_2,\\
 ee'&=\bar\delta_2 x+d\bar\epsilon_2 .
\end{aligned}
\]
The shared variable already has its exchange at $x$. There is no R2 pivot.
The resulting columns in order $(x,d,e)$ are $(0,0,-1)^{\mathsf T}$,
$(0,0,1)^{\mathsf T}$ and $(1,-1,0)^{\mathsf T}$. These recover the
same path as the forest construction. Both routes depend on the source
conventions.

\appendix

\head{Exact types and frequencies}\label{app:type-table}
The 48 rows split the totals in Tables~\ref{tab:cores} and~\ref{tab:census}.
The diagram counts sum over $6\le n\le12$ for $k=2$, $7\le n\le13$ for
$k=3$, and $8\le n\le17$ for $k=4$. Products denote disconnected components.
Read down the left column first.

\tbl{tab:type-counts}{Principal mutation types by number of chords}
\medskip
\begin{minipage}[t]{.47\linewidth}
\centering\small\renewcommand{\arraystretch}{1.1}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}clrr@{}}
\toprule
$k$ & Type & Cores & Diagrams\\
\midrule
2 & rigid & 4 & 252\\
2 & $A_1$ & 3 & 252\\
2 & $A_2$ & 1 & 126\\
2 & $A_3$ & 1 & 84\\
\midrule
3 & rigid & 20 & 180\\
3 & $A_1$ & 30 & 840\\
3 & $A_1^2$ & 5 & 378\\
3 & $A_1\times A_2$ & 6 & 504\\
3 & $A_1^2\times A_2$ & 1 & 126\\
3 & $A_2$ & 16 & 672\\
3 & $A_3$ & 11 & 756\\
3 & $A_4$ & 6 & 504\\
3 & $D_4$ & 1 & 126\\
3 & $D_5$ & 2 & 252\\
3 & $E_6$ & 1 & 84\\
\midrule
4 & rigid & 112 & 3,080\\
4 & $A_1$ & 252 & 20,790\\
4 & $A_1^2$ & 114 & 23,760\\
4 & $A_1^3$ & 7 & 3,696\\
4 & $A_2$ & 156 & 19,899\\
4 & $A_2^2$ & 18 & 6,072\\
4 & $A_3$ & 108 & 23,232\\
4 & $A_3^2$ & 4 & 1,584\\
4 & $A_4$ & 74 & 23,100\\
\bottomrule
\end{tabular*}
\end{minipage}\hfill%
\begin{minipage}[t]{.47\linewidth}
\centering\small\renewcommand{\arraystretch}{1.1}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}clrr@{}}
\toprule
$k$ & Type & Cores & Diagrams\\
\midrule
4 & $A_5$ & 21 & 6,336\\
4 & $A_6$ & 3 & 1,584\\
4 & $A_7$ & 3 & 990\\
4 & $D_4$ & 12 & 4,752\\
4 & $D_5$ & 25 & 11,880\\
4 & $D_6$ & 7 & 3,960\\
4 & $E_6$ & 14 & 6,468\\
4 & $E_7$ & 9 & 4,356\\
4 & $A_1\times A_2$ & 134 & 35,904\\
4 & $A_1\times A_3$ & 45 & 16,632\\
4 & $A_1\times A_4$ & 12 & 5,544\\
4 & $A_1\times D_4$ & 9 & 5,544\\
4 & $A_1\times D_5$ & 6 & 3,168\\
4 & $A_1\times D_6$ & 2 & 990\\
4 & $A_1^2\times A_2$ & 31 & 14,784\\
4 & $A_1^2\times A_3$ & 1 & 792\\
4 & $A_1^2\times D_4$ & 2 & 1,584\\
4 & $A_1^3\times A_2$ & 1 & 792\\
4 & $A_1\times A_2^2$ & 5 & 2,376\\
4 & $A_2\times A_3$ & 16 & 8,316\\
4 & $A_2\times A_4$ & 7 & 3,960\\
4 & $A_2\times A_5$ & 1 & 495\\
\midrule
4 & $\et$ & 3 & 1,485\\
4 & $\Gr(4,8)$ & 1 & 220\\
\bottomrule
\end{tabular*}
\end{minipage}

\head{Frozen dominoes and equal column weights}\label{sec:labels}
Lemma~1 separates mutable functions from one another. The comparison
on the next page also involves frozen dominoes. To check the complement
in Definition~10.4, we tested every mutable representative against the
frozen appearances of its own core. The distinction between a column weight
and a polynomial matters here.

\subh{Two calculations}
One calculation reads the chains in \src, Theorem~9.4, with their ordered
split pairs. The second builds the dominoes by rescaled promotion
(\src, Definition~9.1, Corollary~9.6 and Lemma~9.7). Each computes the
column multidegrees and two exact evaluations. For evaluation $e=1,2$
use column $j$ equal to $(1,x,x^2,x^3)^{\mathsf T}$ with $x=j^e$.
The chain calculation uses integer minors. The promotion calculation
substitutes columns by formulas (12)--(14) of \src\ using rational arithmetic
before rescaling. The two calculations agree at every appearance.

\tbl{tab:domino}{Appearances in the support cores}
\begin{center}\small
\begin{tabular}{@{}crrrrr@{}}
\toprule
$k$ & Cores & All appearances & Mutable & Identifications & Representatives\\
\midrule
2 &9 &90 &9 &1 &8\\
3 &99 &1,485 &189 &18 &171\\
4 &1,215 &24,300 &3,402 &297 &3,105\\
\midrule
Total &1,323 &25,875 &3,600 &316 &3,284\\
\bottomrule
\end{tabular}
\end{center}

\subh{Equal weights, different functions}
After the identifications, just three mixed pairs have the same weight.
They are the alpha and gamma at start 2 in
\[
 (1,c+2),\ (2,c),\ (3,5),\ (c,c+2),\qquad n=c+4,\quad c=5,6,7 .
\]
There are four pairs of raw appearances. At $c=5$ the beta at start 3
also occurs, since it is the alpha at start 2. For example, when $c=6$
the common weight is $(1,2,3,6,7,8,9,10)$. Already the first evaluation
separates each pair.
\begin{center}\small
\begin{tabular}{@{}crr@{}}
\toprule
$c$ & Alpha at start 2 & Gamma at start 2\\
\midrule
5 &52,416 &5,184\\
6 &241,920 &10,080\\
7 &829,440 &17,280\\
\bottomrule
\end{tabular}
\end{center}
This check survives insertion of unused markers. Every chain index is an
endpoint, the terminal marker, or a sticky predecessor, itself an occupied
start. The rules selecting ancestors are preserved. Weights simply relabel,
and the old column values can be assigned to the retained indices of any
larger matrix. The other columns are arbitrary. No classification of
coincidences between two frozen variables is needed.

\head{Changing one chord in six graphs}\label{sec:flip}

Fix $(n,k)$ and join two standard diagrams when they share exactly
$k-1$ whole chords. Compare the ice seeds retaining \emph{only the frozen
domino variables as coefficients}, with all functions in the same
coordinate ring. Mutations keep precisely this set of coefficients fixed.
The tests below are confined to these six graphs.

\term{Computer-checked observation.}
At every edge in Table~\ref{tab:flip} the two sets of frozen domino
functions differ. Every mutation preserving those coefficients fixes the same set,
so no sequence of such mutations connects either endpoint to the other.

\term{Witnesses.}
Equal sets of functions have equal sets of column multidegrees.
They also have equal sets of ordered pairs of evaluation values.
Either discrepancy suffices. We found both at every edge, checking all
edges even after finding the first discrepancy in each graph.

\tbl{tab:flip}{Edges distinguished by each test}
\begin{center}\small
\begin{tabular}{@{}crrrr@{}}
\toprule
$(n,k)$ & Diagrams & Edges & By weight & By evaluation\\
\midrule
$(7,2)$ &6 &8 &8 &8\\
$(8,3)$ &10 &15 &15 &15\\
$(9,3)$ &50 &192 &192 &192\\
$(8,2)$ &20 &68 &68 &68\\
$(10,3)$ &175 &1,225 &1,225 &1,225\\
$(9,4)$ &15 &24 &24 &24\\
\midrule
Total &276 &1,532 &1,532 &1,532\\
\bottomrule
\end{tabular}
\end{center}
For example, at $n=7$ take $(1,3),(3,5)$ and $(1,5),(3,5)$.
The first alpha of the left diagram is frozen and has weight $(2,3,4,7)$,
absent from the right frozen set. The supplement gives one missing
weight per edge. The two edge lists, obtained by direct intersection
and by grouping common deletions, agree exactly.

\subh{Why the modified continuation matters}
The last gamma case of \src, Theorem~9.4 (p.~46), requires the
modified upward continuation indicated by the tilde.
For $(1,5),(2,4)$ at $n=7$, the second chord is sticky with a different
end and no head-to-tail sibling. The correct gamma is
$-\Delta_{2351}=\Delta_{1235}$. The plain continuation gives instead
\[
 \langle235\mid21\mid567\rangle
 =\Delta_{2352}\Delta_{1567}-\Delta_{2351}\Delta_{2567}
 =\Delta_{1235}\Delta_{2567}.
\]
The extra factor is the outer alpha. Gamma is always frozen, so this error
cannot change the principal calculation. Table~\ref{tab:flip} uses a fresh
comparison. It makes no prediction for other graphs, for a comparison
forgetting coefficients, or for the larger ambient frozen sets.

\head{Scope and sources}\label{sec:limitations}

\subh{What the criterion adds}
The chord model and the Narayana count have earlier path descriptions
\tagref{kwz}{6}, \tagref{elt}{7}. The variables, coincidences and exchange
relations come from \src\ and \tagref{cluster}{8}. The restriction lemma
puts these rules on one quiver per forest. The contact count refines the
enumeration and gives the rank law. Neither argument needs a bound on $k$.

The finite-type criterion by rank and the exact atlas stop at four chords.
Theorem~3 concerns induced sets of contacts. The six graphs concern
only the specified coefficients. No classification of ambient extended
clusters, general flip theorem, conclusion about $Z_*$ or priority is claimed.

\subh{References}
{\small\setlength{\parskip}{5pt}
\hypertarget{src}{[1]} C. Even-Zohar, T. Lakrec, M. Parisi, M. Sherman-Bennett, R. Tessler
and L. Williams, \href{https://arxiv.org/abs/2310.17727v3}{\emph{Cluster algebras and tilings for the $m=4$ amplituhedron}}, arXiv:2310.17727v3 (2023), \S\S~3--5, 7, 9--10.\par
\hypertarget{fz}{[2]} S. Fomin and A. Zelevinsky, \href{https://arxiv.org/abs/math/0208229}{\emph{Cluster algebras II: Finite type classification}}, arXiv:math/0208229 (2002), \S\S~1, 9.\par
\hypertarget{scott}{[3]} J. S. Scott, \href{https://arxiv.org/abs/math/0311148}{\emph{Grassmannians and Cluster Algebras}}, arXiv:math/0311148 (2003), Theorem 5 (preprint).\par
\hypertarget{fraser}{[4]} C. Fraser, \href{https://arxiv.org/abs/1702.00385}{\emph{Braid group symmetries of Grassmannian cluster algebras}}, arXiv:1702.00385 (2017), p.~8.\par

\hypertarget{polygon}{[5]} J. H. Przytycki and A. S. Sikora,
\href{https://arxiv.org/abs/math/9811086}{\emph{Polygon dissections and Euler, Fuss, Kirkman and Cayley numbers}}, arXiv:math/9811086 (1998),
Corollary~0.2.\par
\hypertarget{kwz}{[6]} S. N. Karp, L. K. Williams and Y. X Zhang,
\href{https://arxiv.org/abs/1708.09525}{\emph{Decompositions of amplituhedra}}, arXiv:1708.09525 (2017),
Appendix~A with H. Thomas.\par
\hypertarget{elt}{[7]} C. Even-Zohar, T. Lakrec and R. J. Tessler,
\href{https://arxiv.org/abs/2112.02703}{\emph{The Amplituhedron BCFW Triangulation}}, arXiv:2112.02703 (2021),
Definition~2.1 and Proposition~2.15.\par
\hypertarget{cluster}{[8]} C. Even-Zohar, T. Lakrec, M. Parisi, M. Sherman-Bennett,
R. Tessler and L. Williams,
\href{https://arxiv.org/pdf/2402.15568v1}{\emph{A cluster of results on amplituhedron tiles}}, arXiv:2402.15568v1 (2024),
\S\S~3, 6.\par
\hypertarget{bgz}{[9]} M. Barot, C. Geiss and A. Zelevinsky,
\href{https://arxiv.org/abs/math/0411341}{\emph{Cluster algebras of finite type and positive symmetrizable matrices}}, arXiv:math/0411341 (2004),
Theorem~1.2, Propositions~1.4--1.5 and Example~1.6.\par
\hypertarget{pech}{[10]} O. Pechenik,
\href{https://arxiv.org/abs/1209.1355}{\emph{Cyclic sieving of increasing tableaux and small Schr\"oder paths}}, arXiv:1209.1355 (2012),
Proposition~2.3 and the discussion following it.\par
\hypertarget{kim}{[11]} J. S. Kim,
\href{https://dmtcs.episciences.org/articles/2813/download}{\emph{Chain enumeration of $k$-divisible noncrossing partitions of classical types}},
p.~811, equation~(5), citing G. Kreweras.\par
\hypertarget{seven}{[12]} A. Seven,
\href{https://arxiv.org/abs/math/0406545}{\emph{Recognizing cluster algebras of finite type}}, arXiv:math/0406545 (2004),
Theorem~3.1 and \S8.\par}

\subh{A note on process}
{\small
Learned Response Labs is a research collaboration between the author and
AI systems. The author chose the problems and directed the research and
review process. OpenAI Codex and Anthropic Claude Code generated much
of the mathematics, text, software and supporting material in this project.
Earlier calculations underwent internal review across the two systems.
Review of this revision remains incomplete. The computational checks concern the cases specified.

Before release the author checks formal statements and supporting evidence
in a reading edition. The author decides whether to circulate the work.
This document is a \textbf{proof candidate pending external review}.\par}
\end{document}